\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{tikz}
\usepackage{url}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Degree dispersion and eigenvector dispersion of graphs: a conjecture and two questions of Clark}, pdfauthor={Dylan Ireland}}

\calclayout
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{definition}
\newtheorem{question}[theorem]{Question}

\newcommand{\one}{\mathbf 1}
\newcommand{\file}[1]{\texttt{#1}}

\title[Degree dispersion and eigenvector dispersion]{Degree dispersion and eigenvector dispersion of graphs:\\ a conjecture and two questions of Clark}
\author{Dylan Ireland}
\date{December 2026}

\begin{document}

\begin{abstract}
Let $c_d$ and $c_e$ be the squared coefficients of variation of the degrees and of the principal eigenvector of a
connected graph, and let $\gamma$ be the ratio of the largest and the smallest entry of this eigenvector. Clark (2024)
studied the number $\Gamma=(c_d-c_e)/\gamma^2$, conjectured that among all connected graphs with $n$ vertices it is
largest for the star and never above $1/4$, and asked two questions. We prove the conjecture and show that the star is
the only extremal graph. All connected graphs satisfy $-1/27<\Gamma<1/4$, and both constants are best possible. This
answers the first question. It was proved first by Gebendorfer in September 2026, and we found it independently. The
second question was whether $c_e$ can tend to $0$ while $c_d$ tends to infinity. This is impossible, because
$c_d\le4c_e/(1-c_e)^2$ whenever $c_e<1$. Equality holds exactly for the regular graphs and for the bipartite graphs in
which all vertices on the same side have the same degree. The proofs are short. They start from the fact that the
covariance of the degrees and the entries of the eigenvector, scaled to mean $1$, is the difference between the largest
eigenvalue and the mean degree.
\end{abstract}

\maketitle

\section{Introduction}

\subsection{The conjecture and the questions}

All graphs in this paper are finite, simple and connected. Let $G$ be such a graph with $n\ge2$ vertices, let $A$ be its
adjacency matrix and $\lambda$ the largest eigenvalue of $A$. By the theorem of Perron and Frobenius there is an
eigenvector $x$ for $\lambda$ with positive entries, and it is unique up to a positive factor. It is called the
\emph{principal eigenvector} of $G$, and
\[
  \gamma(G)=\frac{\max_ix_i}{\min_ix_i}
\]
is called the \emph{principal ratio} of $G$.

For positive numbers $v_1,\dots,v_n$ with mean $\mu$ and standard deviation $\sigma$ let $c(v)=(\sigma/\mu)^2$. This is
the square of the coefficient of variation. The mean of the numbers $v_i^2$ is $\sigma^2+\mu^2$, so
\begin{equation}\label{eq:c}
  1+c(v)=\frac{n\sum_iv_i^2}{\bigl(\sum_iv_i\bigr)^2} .
\end{equation}
Nothing changes if all $v_i$ are multiplied by the same positive number. Let $d=(d_1,\dots,d_n)$ be the vector of the
degrees of $G$. We write $c_d(G)=c(d)$ and $c_e(G)=c(x)$, or only $c_d$ and $c_e$ if the graph is clear. Both numbers
are $0$ if $G$ is regular, and both are positive if $G$ is not regular.

Clark \cite{Clark} proposed $c_e$ as a measure for the irregularity of a network, because the principal ratio depends
only on the two extreme entries of $x$, and studied how $\gamma$, $c_e$ and $c_d$ are related. The dispersions of the
degrees and of the principal eigenvector are compared there by the number
\begin{equation}\label{eq:Gamma}
  \Gamma(G)=\frac{c_d(G)-c_e(G)}{\gamma(G)^2} .
\end{equation}
(In the preprint version, arXiv:2202.00325, $\Gamma$ has the opposite sign.) Clark proved that $c_d$ and $c_e$ are at
most $\gamma^2-1$, which gives $|\Gamma(G)|<1$, and that $\Gamma(K_{1,n-1})$ tends to $1/4$ when $n$ tends to infinity
\cite[Theorem 4.3]{Clark}. Here $K_{1,n-1}$ is the star with $n$ vertices. At the end of the paper there are the
following conjecture and two questions. That the star is meant to be extremal for every $n$ is said at the end of its
introduction.

\begin{conjecture}[Clark {\cite[Conjecture 4.4]{Clark}}]\label{conj}
Every connected graph $G$ satisfies $\Gamma(G)\le1/4$, and among all connected graphs with $n$ vertices the star has the
largest value of $\Gamma$.
\end{conjecture}

\begin{question}[Clark {\cite[Section 4]{Clark}}]\label{q}\leavevmode
\begin{enumerate}
\item[(a)] Are there constants $\varepsilon_1,\varepsilon_2>0$ such that
$-1+\varepsilon_1\le\Gamma(G)\le1-\varepsilon_2$ for all connected graphs $G$?
\item[(b)] Are there connected graphs $G_1,G_2,\dots$ such that $c_e(G_k)$ decreases to $0$ and $c_d(G_k)$ increases to
infinity?
\end{enumerate}
\end{question}

\subsection{Results}

We prove the conjecture and answer both questions. The answer to the first question, Theorem~\ref{thm:bounds}, was found
first by Gebendorfer \cite{Geb}, see Section~\ref{sec:known}. A bipartite graph is called \emph{semiregular} if all
vertices on the same side have the same degree. All complete bipartite graphs $K_{p,q}$ are semiregular.

\begin{theorem}\label{thm:main}
Let $G$ be a connected graph with at least two vertices, and let $s=\sqrt{1+c_d(G)}$. Then
\begin{equation}\label{eq:main}
  c_e(G)\ge\frac{s-1}{s+1} .
\end{equation}
Equality holds if and only if $G$ is regular or bipartite and semiregular.
\end{theorem}

If $c_e<1$, then \eqref{eq:main} says that $s\le(1+c_e)/(1-c_e)$. Since $c_d=s^2-1$, this is the same as
\begin{equation}\label{eq:cd}
  c_d(G)\le\frac{4\,c_e(G)}{\bigl(1-c_e(G)\bigr)^2} .
\end{equation}
For $K_{p,q}$ we shall see that $c_e=\bigl(\frac{\sqrt p-\sqrt q}{\sqrt p+\sqrt q}\bigr)^2$. These numbers are dense in
$[0,1)$, so \eqref{eq:cd} is sharp for a dense set of values of $c_e$.

\begin{corollary}\label{cor}
Let $G_1,G_2,\dots$ be connected graphs. If $c_e(G_k)$ tends to $0$, then $c_d(G_k)$ tends to $0$ as well. If $c_d(G_k)$
tends to infinity, then $\liminf c_e(G_k)\ge1$.
\end{corollary}

So the answer to Question~\ref{q}(b) is no. The stars show that the number $1$ in the corollary is the right one:
$c_d(K_{1,n-1})$ tends to infinity and $c_e(K_{1,n-1})$ tends to $1$ \cite[Table 1]{Clark}. There is no bound for $c_e$
in terms of $c_d$ alone. If $G$ is not regular, then for the Cartesian powers of $G$ the number $c_d$ tends to $0$ and
$c_e$ tends to infinity \cite[Theorem 3.20]{Clark}.

\begin{theorem}\label{thm:star}
For real numbers $t\ge1$ let
\begin{equation}\label{eq:psi}
  \psi(t)=\frac14\Bigl(1-\frac1{t^2}\Bigr)^2\Bigl(1-\frac{4t^2}{(t+1)^4}\Bigr) .
\end{equation}
This function is strictly increasing with $\psi(1)=0$, and it tends to $1/4$ when $t$ tends to infinity. Every connected
graph $G$ with $n\ge2$ vertices satisfies
\begin{equation}\label{eq:gammabound}
  \Gamma(G)\le\psi(\gamma(G))\qquad\text{and}\qquad\Gamma(G)\le\Gamma(K_{1,n-1})=\psi(\sqrt{n-1})<\frac14 .
\end{equation}
Equality holds in the first inequality for the same graphs as in Theorem~\ref{thm:main}, and in the second one only for
the star.
\end{theorem}

\begin{theorem}[Gebendorfer {\cite[Theorem 4.1]{Geb}}]\label{thm:bounds}
Every connected graph $G$ satisfies $-\frac1{27}<\Gamma(G)<\frac14$. Neither of the two constants can be replaced by a
better one.
\end{theorem}

So Conjecture~\ref{conj} is true, and the answer to Question~\ref{q}(a) is yes. The largest possible constants are
$\varepsilon_1=\frac{26}{27}$ and $\varepsilon_2=\frac34$.

\subsection{What was known}\label{sec:known}

It is known that the star has the largest $c_d$ among all connected graphs with $n$ vertices. Clark \cite[Theorem
4.2]{Clark} quotes this from Gutman, Furtula and Elphick \cite[Theorem 4]{GFE}. We use it in Section~\ref{sec:star},
where we also repeat a short proof. The graph with the largest $c_e$ is known, too. For $n\ge6$ it is a complete graph
with four vertices and a path attached to one of them. This was conjectured by R\"ucker, R\"ucker and Gutman \cite{RRG}
and again in \cite[Conjecture 4.1]{Clark}, and it was proved by Csikv\'ari and Harangi \cite{CH}.

Theorem~\ref{thm:bounds} is due to Gebendorfer. It is Theorem 4.1 of a manuscript of 7 September 2026 \cite{Geb}, which we
found only after we had proved the theorem ourselves. The manuscript uses $\Gamma$ with the sign of Clark's preprint, so
its bounds are $-\frac14$ and $\frac1{27}$. Its proof rests on the same two estimates as our Lemma~\ref{lem:interval}, and
it shows with the same graphs as our Section~\ref{sec:lower} that $\frac1{27}$ is best possible. The manuscript also
proves by counting that the star is the only graph with the largest $c_d$, with an exact formula for the difference
\cite[Theorem 2.1]{Geb}. It says that it does not prove the other half of Conjecture~\ref{conj}, that the star has the
largest $\Gamma$ for every fixed $n$. Its presentation on GitHub reports a computation of this for $n\le7$.
Theorems~\ref{thm:main} and~\ref{thm:star} and the answer to Question~\ref{q}(b) are not in it, and we have not found
earlier work on them.

\subsection{An example}

There are six connected graphs with four vertices. For the cycle $C_4$ and the complete graph $K_4$ all numbers are $0$,
except $\gamma=1$. Table~\ref{tab:four} has the other four. For example, the path $P_4$ has the degrees $1,2,2,1$ and
the principal eigenvector $(1,\varphi,\varphi,1)$ with $\varphi=\frac12(1+\sqrt5)$, so $c_d=\frac19$ and
$\gamma=\varphi$. The star $K_{1,3}$ has the principal eigenvector $(\sqrt3,1,1,1)$, and both sides of \eqref{eq:main}
are $7-4\sqrt3$.

\begin{table}[ht]
\centering
\begin{tabular}{lccccc}
\toprule
graph & $c_d$ & $c_e$ & $\frac{s-1}{s+1}$ & $\gamma$ & $\Gamma$\\
\midrule
star $K_{1,3}$ & $0.3333$ & $0.0718$ & $0.0718$ & $1.7321$ & $0.0872$\\
path $P_4$ & $0.1111$ & $0.0557$ & $0.0263$ & $1.6180$ & $0.0212$\\
$K_4$ without one edge & $0.0400$ & $0.0152$ & $0.0098$ & $1.2808$ & $0.0151$\\
triangle with a pendant edge & $0.1250$ & $0.0640$ & $0.0294$ & $2.1701$ & $0.0130$\\
\bottomrule
\end{tabular}
\caption{The connected graphs with four vertices that are not regular, rounded to four digits.}
\label{tab:four}
\end{table}

\section{The inequality between the two dispersions}\label{sec:main}

In this section we prove Theorem~\ref{thm:main} and Corollary~\ref{cor}. Let $\one$ be the vector with all entries $1$,
and let $D$ be the mean of the degrees.

\begin{proof}[Proof of the inequality in Theorem~\ref{thm:main}]
We scale $x$ such that the mean of its entries is $1$. The vector of the degrees is $d=A\one$. Therefore
\[
  \sum_id_ix_i=\one^{\mathsf T}Ax=\lambda\,\one^{\mathsf T}x=\lambda n .
\]
So the mean of the products $d_ix_i$ is $\lambda$, and the covariance of the degrees and the entries of $x$ is
\begin{equation}\label{eq:cov}
  \frac1n\sum_i(d_i-D)(x_i-1)=\lambda-D .
\end{equation}
The variances of the two vectors are $D^2c_d$ and $c_e$. By the inequality of Cauchy and Schwarz
\begin{equation}\label{eq:CS}
  (\lambda-D)^2\le D^2c_d\,c_e=D^2(s^2-1)\,c_e .
\end{equation}
On the other hand, all eigenvalues of $A$ lie in $[-\lambda,\lambda]$, so $\lambda^2$ is the largest eigenvalue of
$A^2$, and
\begin{equation}\label{eq:Hof}
  \lambda^2\ge\frac{\one^{\mathsf T}A^2\one}{\one^{\mathsf T}\one}=\frac1n\sum_id_i^2=D^2(1+c_d)=D^2s^2 .
\end{equation}
This lower bound for $\lambda$ is due to Hofmeister \cite{Hof}. Hence $\lambda-D\ge D(s-1)\ge0$, and \eqref{eq:CS} gives
\begin{equation}\label{eq:final}
  (s-1)^2\le(s^2-1)\,c_e .
\end{equation}
If $s>1$, we divide by $s^2-1$ and get \eqref{eq:main}. If $s=1$, then \eqref{eq:main} says that $c_e\ge0$.
\end{proof}

\begin{proof}[The case of equality]
If $G$ is regular, then $s=1$ and $c_e=0$, and equality holds. Now let $s>1$ and suppose that equality holds in
\eqref{eq:main}, and hence in \eqref{eq:final}. Then
\[
  D^2(s-1)^2\le(\lambda-D)^2\le D^2(s^2-1)\,c_e=D^2(s-1)^2,
\]
so $\lambda=Ds$, and equality holds in \eqref{eq:Hof}. This means that $\one$ is an eigenvector of $A^2$ for the
eigenvalue $\lambda^2$. The eigenspace of $A^2$ for $\lambda^2$ is spanned by the eigenvectors of $A$ for $\lambda$ and
for $-\lambda$. Since $G$ is connected, the eigenvectors for $\lambda$ are the multiples of $x$, and $-\lambda$ is an
eigenvalue only if $G$ is bipartite. If it is one, then its eigenvectors are the multiples of the vector $x'$ that is
equal to $x$ on one side and to $-x$ on the other side.

If $G$ were not bipartite, then $\one$ would be a multiple of $x$, and $G$ would be regular, which contradicts $s>1$. So
$G$ is bipartite, and $\one=\alpha x+\beta x'$ with real numbers $\alpha$ and $\beta$. Hence all entries of $x$ on one
side are $1/(\alpha+\beta)$, and all entries on the other side are $1/(\alpha-\beta)$. If $i$ is a vertex and $y$ is the
entry of $x$ on the side that does not contain $i$, then $\lambda x_i=d_iy$. So $d_i$ depends only on the side of $i$,
and $G$ is semiregular.

Conversely, let $G$ be bipartite with the degree $p$ for all vertices on one side and the degree $q$ for all vertices on
the other side. The vector $x$ with the entries $\sqrt p$ on the first side and $\sqrt q$ on the second side satisfies
$Ax=\sqrt{pq}\,x$, since $p\sqrt q=\sqrt{pq}\sqrt p$ and $q\sqrt p=\sqrt{pq}\sqrt q$. Its entries are positive, so it is
the principal eigenvector. If $G$ has $m$ edges, then there are $m/p$ and $m/q$ vertices on the two sides, and
\begin{gather*}
  n=\frac{m(p+q)}{pq},\qquad\sum_id_i=2m,\qquad\sum_id_i^2=m(p+q),\\
  \sum_ix_i=\frac{m(\sqrt p+\sqrt q)}{\sqrt{pq}},\qquad\sum_ix_i^2=2m .
\end{gather*}
With \eqref{eq:c} this gives
\begin{equation}\label{eq:semi}
  1+c_d=\frac{(p+q)^2}{4pq},\qquad 1+c_e=\frac{2(p+q)}{(\sqrt p+\sqrt q)^2},\qquad s=\frac{p+q}{2\sqrt{pq}} .
\end{equation}
So both sides of \eqref{eq:main} are $\bigl(\frac{\sqrt p-\sqrt q}{\sqrt p+\sqrt q}\bigr)^2$, and equality holds.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor}]
The first statement follows from \eqref{eq:cd}. If $c_d(G_k)$ tends to infinity, then so does $s_k=\sqrt{1+c_d(G_k)}$,
and $(s_k-1)/(s_k+1)$ tends to $1$. So the second statement follows from \eqref{eq:main}.
\end{proof}

The proof of \eqref{eq:main} uses only that $A$ is symmetric and irreducible and that its entries are not negative. So
the inequality also holds for connected graphs with positive weights on the edges, if $d$ is the vector of the row sums
of $A$.

\section{The star has the largest \texorpdfstring{$\Gamma$}{Gamma}}\label{sec:star}

\begin{lemma}\label{lem:interval}
Let $0<a\le b$, and let $v_1,\dots,v_n$ be numbers with $a\le v_i\le b$. Then $1+c(v)\le\frac{(a+b)^2}{4ab}$. Every
connected graph with the principal ratio $\gamma$ satisfies
\begin{equation}\label{eq:ratio}
  1+c_d\le\frac14\Bigl(\gamma+\frac1\gamma\Bigr)^2\qquad\text{and}\qquad 1+c_e\le\frac{(\gamma+1)^2}{4\gamma} .
\end{equation}
\end{lemma}

\begin{proof}
Let $\mu$ be the mean of the $v_i$ and $M$ the mean of the $v_i^2$. All products $(v_i-a)(b-v_i)$ are nonnegative, and
their mean is $(a+b)\mu-ab-M$. So
\[
  M\le(a+b)\mu-ab=\frac{(a+b)^2\mu^2}{4ab}-\frac{\bigl((a+b)\mu-2ab\bigr)^2}{4ab}\le\frac{(a+b)^2}{4ab}\,\mu^2,
\]
and $1+c(v)=M/\mu^2$. The second inequality in \eqref{eq:ratio} is the case $v=x$, where $b/a=\gamma$. For the first one
we note that $\lambda x_i$ is the sum of the entries of $x$ at the $d_i$ neighbors of $i$. Let $x_{\min}$ and $x_{\max}$
be the smallest and the largest entry of $x$. Then $d_ix_{\min}\le\lambda x_i\le\lambda x_{\max}$ and
$d_ix_{\max}\ge\lambda x_i\ge\lambda x_{\min}$. So all degrees lie between $a=\lambda/\gamma$ and $b=\lambda\gamma$, and
for these numbers $(a+b)^2/(4ab)=\frac14(\gamma+1/\gamma)^2$.
\end{proof}

For $t\ge1$ let
\begin{equation}\label{eq:f}
  f(t)=t^2-1-\frac{t-1}{t+1}=(t-1)\Bigl(t+1-\frac1{t+1}\Bigr) .
\end{equation}
Both factors on the right side are nonnegative and strictly increasing for $t\ge1$, so $f$ is strictly increasing, and
$f(1)=0$. For $u=\frac12(t+1/t)$ we have $u^2-1=\frac14(t-1/t)^2$ and $\frac{u-1}{u+1}=\bigl(\frac{t-1}{t+1}\bigr)^2$.
Hence
\begin{equation}\label{eq:fpsi}
  f\Bigl(\frac12\Bigl(t+\frac1t\Bigr)\Bigr)=\frac14\Bigl(t-\frac1t\Bigr)^2-\Bigl(\frac{t-1}{t+1}\Bigr)^2
  =\frac14\Bigl(t-\frac1t\Bigr)^2\Bigl(1-\frac{4t^2}{(t+1)^4}\Bigr)=t^2\psi(t) .
\end{equation}

\begin{proof}[Proof of Theorem~\ref{thm:star}]
\emph{The function $\psi$.} For $t\ge1$ the number $t+1/t$ is strictly increasing, and so
$\frac{2t}{(t+1)^2}=\frac2{t+2+1/t}$ is strictly decreasing. It is at most $\frac12$ and tends to $0$. Therefore the two
factors $\bigl(1-\frac1{t^2}\bigr)^2$ and $1-\frac{4t^2}{(t+1)^4}$ in \eqref{eq:psi} are strictly increasing, the first
one starts with $0$ and the second one is positive, both are smaller than $1$, and both tend to $1$. This proves what
the theorem says about $\psi$, and also that $\psi(t)<\frac14$ for all $t$.

\emph{The first inequality.} Let $G$ be a connected graph, $\gamma=\gamma(G)$ and $s=\sqrt{1+c_d(G)}$. By
Theorem~\ref{thm:main}
\begin{equation}\label{eq:diff}
  c_d(G)-c_e(G)\le s^2-1-\frac{s-1}{s+1}=f(s),
\end{equation}
with equality if and only if $G$ is regular or semiregular. By \eqref{eq:ratio} we have $s\le\frac12(\gamma+1/\gamma)$.
Since $f$ is increasing, \eqref{eq:fpsi} shows that $c_d(G)-c_e(G)\le\gamma^2\psi(\gamma)$, and this is the first
inequality in \eqref{eq:gammabound}. Equality implies equality in \eqref{eq:diff}. Conversely, if $G$ is regular, then
$\Gamma(G)=0=\psi(1)$. If $G$ is semiregular with the degrees $p\ge q$, then $\gamma=\sqrt{p/q}$, and \eqref{eq:semi}
gives $s=\frac12(\gamma+1/\gamma)$. So equality holds.

\emph{The star.} The star $K_{1,n-1}$ is semiregular with the degrees $n-1$ and $1$, so $\gamma=\sqrt{n-1}$ and
$\Gamma(K_{1,n-1})=\psi(\sqrt{n-1})<\frac14$. Now let $G$ be any connected graph with $n$ vertices.

If $\gamma(G)\le\sqrt{n-1}$, then $\Gamma(G)\le\psi(\gamma(G))\le\psi(\sqrt{n-1})$. Suppose that both are equalities.
Then $\gamma(G)=\sqrt{n-1}$, and $G$ is regular or semiregular. If $G$ is regular, then $\gamma(G)=1$, so $n=2$, and $G$
is the star $K_{1,1}$. If $G$ is semiregular with the degrees $p\ge q$, then $p/q=n-1$. Since $p\le n-1$, this gives
$p=n-1$ and $q=1$, and $G$ is the star.

If $\gamma(G)>\sqrt{n-1}$, then $n\ge3$, because the only connected graph with two vertices has $\gamma=1$. We use the
known inequality
\begin{equation}\label{eq:GFE}
  1+c_d(G)\le\frac{n^2}{4(n-1)}
\end{equation}
from \cite[Theorem 4]{GFE}. Here is a proof. Let $m$ be the number of edges. Two different edges have at most one vertex
in common, so $\sum_i\frac{d_i(d_i-1)}2\le\frac{m(m-1)}2$. Since $\sum_id_i=2m$, this means that $\sum_id_i^2\le m^2+m$.
As $m\ge n-1$, we get $1+c_d\le\frac{n(m^2+m)}{4m^2}=\frac n4\bigl(1+\frac1m\bigr)\le\frac n4\cdot\frac n{n-1}$. For
$t=\sqrt{n-1}$ the inequality \eqref{eq:GFE} says that $s\le\frac12(t+1/t)$. So \eqref{eq:diff} and \eqref{eq:fpsi} give
$c_d(G)-c_e(G)\le(n-1)\,\psi(\sqrt{n-1})$. This number is positive because $n\ge3$, and therefore
\[
  \Gamma(G)\le\frac{n-1}{\gamma(G)^2}\,\psi(\sqrt{n-1})<\psi(\sqrt{n-1}). \qedhere
\]
\end{proof}

\section{The lower bound}\label{sec:lower}

\begin{proof}[Proof of Theorem~\ref{thm:bounds}]
The upper bound follows from Theorem~\ref{thm:star}, and it is best possible because
$\Gamma(K_{1,n-1})=\psi(\sqrt{n-1})$ tends to $\frac14$.

For the lower bound let $\gamma=\gamma(G)$. If $G$ is regular, then $\Gamma(G)=0$. Otherwise $c_d(G)>0$, and
\eqref{eq:ratio} says that $c_e(G)\le\frac{(\gamma-1)^2}{4\gamma}$. So
\[
  \Gamma(G)>-\frac{c_e(G)}{\gamma^2}\ge-\frac{(\gamma-1)^2}{4\gamma^3}\ge-\frac1{27} .
\]
For the last step put $y=1/\gamma$. The mean of the three nonnegative numbers $2y$, $1-y$, $1-y$ is $\frac23$, so their
product $2y(1-y)^2$ is at most $\frac8{27}$, and $\frac{(\gamma-1)^2}{4\gamma^3}=\frac{y(1-y)^2}4\le\frac1{27}$.

It remains to find graphs with $\Gamma$ close to $-\frac1{27}$. The estimates show what they should look like: the
degrees are nearly equal, $\gamma$ is $3$, and $x$ has only two different entries. Let $a\ge2$ be an integer. Take a
complete graph with $a+1$ vertices and a graph $B$ with $3(a+1)$ vertices in which every vertex has the degree $a-2$,
for example three copies of the complement of a cycle with $a+1$ vertices. Join every vertex of the complete graph to
three vertices of $B$ such that every vertex of $B$ is joined to exactly one vertex of the complete graph. This gives a
connected graph $H_a$ with $4(a+1)$ vertices. With three copies of the complement of a cycle it is the graph that
Gebendorfer calls $H_{a+1}$ \cite[Section 4.2]{Geb}. Figure~\ref{fig:H4} shows $H_4$, where $B$ is a cycle.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[v/.style={circle,draw,inner sep=1.4pt,font=\footnotesize}]
  \foreach \i in {0,...,4} \node[v] (a\i) at (90+72*\i:1.25) {3};
  \foreach \i in {0,...,14} \node[v] (b\i) at (90+24*\i:2.55) {1};
  \foreach \i/\j in {0/1,0/2,0/3,0/4,1/2,1/3,1/4,2/3,2/4,3/4} \draw (a\i)--(a\j);
  \foreach \i/\j in {0/14,0/0,0/1,1/2,1/3,1/4,2/5,2/6,2/7,3/8,3/9,3/10,4/11,4/12,4/13} \draw (a\i)--(b\j);
  \foreach \i/\j in {0/1,1/2,2/3,3/4,4/5,5/6,6/7,7/8,8/9,9/10,10/11,11/12,12/13,13/14,14/0} \draw (b\i)--(b\j);
\end{tikzpicture}
\caption{The graph $H_4$ and its principal eigenvector. The numbers at the neighbors of a vertex add up to five times
the number at the vertex. Here $c_d=\frac3{16}$, $c_e=\frac13$ and $\Gamma=-\frac7{432}$.}\label{fig:H4}
\end{figure}

Let $x$ be the vector with the entry $3$ at the vertices of the complete graph and the entry $1$ at the vertices of $B$.
The sum of the entries at the neighbors is $3a+3=3(a+1)$ for a vertex of the complete graph, and $3+(a-2)=a+1$ for a
vertex of $B$. So $x$ is the principal eigenvector, with $\lambda=a+1$ and $\gamma=3$. One quarter of the vertices have
the entry $3$ and the degree $a+3$, the others have the entry $1$ and the degree $a-1$. The entries of $x$ have the mean
$\frac32$, and their squares have the mean $3$. The degrees have the mean $a$ and the variance
$\frac14(3^2+3\cdot1^2)=3$. So
\begin{equation}\label{eq:H}
  c_e(H_a)=\frac13,\qquad c_d(H_a)=\frac3{a^2},\qquad\Gamma(H_a)=\frac19\Bigl(\frac3{a^2}-\frac13\Bigr)=-\frac1{27}+\frac1{3a^2},
\end{equation}
and this tends to $-\frac1{27}$ when $a$ tends to infinity.
\end{proof}

\section{Open questions}\label{sec:open}

Which connected graphs with $n$ vertices have the smallest $\Gamma$? The graphs $H_a$ are not optimal for small $n$. For
$n\le4$ the smallest value is $0$, and for $n=5,6,7$ it is $-0.0025\dots$, $-0.0103\dots$ and $-0.0131\dots$, while
$H_4$ with its $20$ vertices has $\Gamma=-0.0162\dots$. The graph with five vertices is a triangle with a path of length
$2$ attached.

Theorem~\ref{thm:main} gives the smallest possible $c_e$ for given $c_d$. How large can $c_e$ be if $c_d$ and $n$ are
given? In the graph with the largest $c_e$ for given $n\ge6$ all degrees except five are $2$, so there $c_d$ is small
when $n$ is large.

\section{Programs}\label{sec:programs}

Two programs accompany this paper as ancillary files. They are written in Python, need no other packages and share no
code. Each of them runs for less than a minute. The proofs do not use them.

The program \file{verify.py} works with fractions and with intervals that contain the largest eigenvalue and the entries
of the principal eigenvector, so there are no rounding errors. It checks Theorems~\ref{thm:main}, \ref{thm:star}
and~\ref{thm:bounds}, with all cases of equality, for all $995$ connected graphs with $2$ to $7$ vertices, up to
isomorphism, and for $160$ kites, double stars, complete split graphs and other graphs with $8$ to $12$ vertices. It
also checks \eqref{eq:H} for $2\le a\le25$ and computes the numbers in Table~\ref{tab:four} and in
Section~\ref{sec:open}.

The program \file{second\_check.py} works with floating point numbers and follows the proofs. For all trees with $3$ to
$12$ vertices, for $800$ random graphs with up to $24$ vertices and for semiregular graphs it computes the principal
eigenvector by another method and checks \eqref{eq:cov}, \eqref{eq:CS}, \eqref{eq:Hof}, \eqref{eq:ratio},
\eqref{eq:diff}, \eqref{eq:GFE} and the theorems.

\subsection*{Acknowledgments}
The proofs, the programs and the text were made with generative AI tools under the author's direction. The author takes
full responsibility for the contents.

\end{document}